\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.13in,textheight=9.1in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{21,60,88}
\definecolor{sea}{RGB}{0,105,112}
\definecolor{ochre}{RGB}{161,68,24}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}

\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\M}{\mathcal M}
\newcommand{\Vol}{\mathcal V}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ch}{\mathfrak c}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks[1]
\title[Szegedy's problem and Hilbert irreducibility]{Uniform Hilbert irreducibility
and Szegedy's problem}
\author[Khai-Hoan Nguyen-Dang]{Khai-Hoan Nguyen-Dang}
\address{Morningside Center of Mathematics, Academy of Mathematics and Systems
Science, Chinese Academy of Sciences, Beijing, China}
\date{}
\hypersetup{pdftitle={Uniform Hilbert irreducibility and Szegedy's
problem},pdfauthor={Khai-Hoan Nguyen-Dang},
pdfsubject={Reducible shifts of integral polynomials and uniform bounds for Galois specializations},
pdfkeywords={Hilbert irreducibility, Szegedy's problem, polynomial values, Galois groups, rational points}}
\begin{document}

\begin{abstract}
Let $\ell$ be the least prime divisor of $d\ge2$. We show that among polynomials
$P\in\Z[X]$ of degree $d$, the maximum number of shifts $P(X)+b$, $1\le b\le N$, reducible over $\Q$ is asymptotic to $\gamma_\ell N^{1/\ell}$. Moreover, we give a finite procedure for computing $\gamma_\ell$. In every even degree the main term is $\sqrt{8N/3}$.
For $k$ polynomials of degree $d$, the least positive shift making all of them irreducible has order $k^{\ell/(\ell-1)}$ in the worst case, even for monic polynomials. 

We also prove a uniform Hilbert irreducibility theorem. More precisely, in a box of $n$ arithmetic progressions of length $N$, the specialized Galois group lies in a conjugate of a prescribed subgroup of index $m$ for $O(N^{n-1+1/m})$ good parameters. The constant depends only on $n$, the total degree of the equation
and the degree of the number field. The proofs use uniform Mordell and a truncated height inequality.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How far must one move the constant term of an integral polynomial
to make it irreducible over $\Q$? For each $P\in\Z[X]$ of degree
$d\ge1$, Hilbert's irreducibility theorem \cite{Hil} gives infinitely
many integers $b$ for which $P(X)+b$ is irreducible. In 1984
M.~Szegedy asked whether one can bound $|b|$ in terms of $d$ alone
\cite[p.~284]{Gyo}, \cite[p.~363]{Haj}.

Gy\H ory \cite[Theorem~1]{Gyo} gave an effective bound in terms of
the degree $d$ and the number $\omega(a)$ of distinct prime divisors
of the leading coefficient $a$. This settled the monic case.
Hajdu \cite[Theorem~1]{Haj} treated coprime integral pencils $P+bQ$,
$\deg P=d>\deg Q$, allowing $b\ge0$ and replacing $\omega(a)$ by
$\omega(a\Res(P,Q))$. For cubics see also
Schleischitz \cite[Corollary~1.7]{Schl}.

A related question of Yasumoto concerns an irreducible polynomial
$F(T,Y)$ over a fixed number field $K$, of positive degree in $Y$.
Does the total degree alone bound the least positive integer $t$
for which $F(t,Y)$ remains irreducible over $K$?
See \cite[Open Problem~1]{Yas}, \cite[p.~294]{SZ} and
\cite[Remark~2.1]{BPW}. Over $\Q$, D\`ebes and Walkowiak
\cite[Proposition~5.2, pp.~1072--1073]{DW} deduced such a bound
from uniform Mordell by a shifted power substitution.
D\`ebes discussed this argument with Zannier. Applied to $P(X)+T$,
their result and the uniform Mordell theorem \cite{AAC,U} already
give an affirmative answer to Szegedy's question.

We study the size of the exceptional set. How many shifts in a given
interval can fail if we allow $P$ to vary with the interval? How far
must we go to find one shift that works for several polynomials at once?

\subsection{Constant shifts}
Write $[N]=\{1,\ldots,N\}$ for $N\ge1$. Fix $d\ge2$ and let
$\ell$ be its least prime divisor. For $N,k\ge1$ define
\begin{align*}
 R_d(N)&=\max_P\#\{b\in[N]: P(X)+b\ \text{is reducible over }\Q\},\\
 S_d(k)&=\sup_{P_1,\ldots,P_k}
 \min\{b\in\Z_{>0}: P_i(X)+b\ \text{is irreducible over }\Q
                 \text{ for all }i\}.
\end{align*}
All polynomials here lie in $\Z[X]$ and have degree $d$. We put
$\min\varnothing=\infty$.

\begin{main}[Constant shifts]\label{thm:A}
Let $s$ be the least divisor of $d$ greater than $\ell$ that is
either prime or equal to $4$, with $s=\infty$ if none exists. Then
\begin{equation}\label{eq:max}
 R_d(N)=\gamma_\ell N^{1/\ell}+
 \begin{cases}
 O_d(N^{1/s}) & (s<\infty),\\
 O_{d,\varepsilon}(N^\varepsilon) & (s=\infty)
 \end{cases}
\end{equation}
for every $\varepsilon>0$. The constants $\gamma_\ell$, defined in
\eqref{eq:gamma}, are effectively computable. In particular,
$\gamma_2=\sqrt{8/3}$ and $\gamma_3=3(96/25)^{1/3}$.
In degrees two and three the error is $O(1)$. Moreover,
\begin{equation}\label{eq:simul}
             S_d(k)\asymp_d k^{\ell/(\ell-1)}.
\end{equation}
The order in \eqref{eq:simul} is unchanged if all $P_i$ are required
to be monic.
\end{main}

The exponent in \eqref{eq:simul} is already visible in the gaps
between consecutive $\ell$th powers. Up to $L^\ell$ these gaps
are at most $\ell L^{\ell-1}$. With that many translates of
$X^d$ one can arrange that every shift up to $L^\ell$ fails
for at least one polynomial. The reverse inequality follows by
summing the single-polynomial bound. The difficulty in estimating
$R_d(N)$ is that, starting in degree four, a reducible polynomial
need not have a rational root.

For a single $P\in\Q[X]$ of degree $d\ge2$, put
\[
 \mathcal R_P=\{t\in\Q:P(X)-t\text{ is reducible over }\Q\},
 \qquad
 r(P)=\min_{\substack{P=U\circ V\\U,V\in\Q[X],\ \deg U>1}}\deg U .
\]
Here $U=P$ is allowed. We use $P(X)-t$ to describe the exceptional
values, so a shift by $b$ corresponds to $t=-b$.
If $P=U\circ V$ and $\deg U>1$, then $U(\Q)\subseteq\mathcal R_P$,
since $V(X)-x$ divides $P(X)-U(x)$. The least possible degree of
such an outer factor controls the count. For every rational
arithmetic progression $I$ of length $N$,
\begin{equation}\label{eq:individual}
             \#(\mathcal R_P\cap I)\ll_d N^{1/r(P)} .
\end{equation}
For each fixed $P$ this order is attained along a sequence of
progressions. To prove \eqref{eq:individual} we study the action of
inertia at infinity on the roots. In odd degree a circulant matrix
over $\mathbb F_2$ identifies the polynomial images that can
contribute to the main term. The more detailed description in
\S\ref{sec:individual} also uses the classification of reducible
differences of polynomials \cite{BKN,Kon}.

\subsection{Hilbert specializations}
Let $K$ be a number field of degree at most $b_0$. A progression
in $K$ is $I=a+h[N]$ with $a\in K$, $h\in K^\times$. A box is a
product of such progressions, each of length $N$.
Let $\mathbf T=(T_1,\ldots,T_n)$, $n\ge1$, and let
$F\in K[\mathbf T,Y]$ have total degree at most $D$ and positive
$Y$-degree. Assume that $F$ is irreducible in $K(\mathbf T)[Y]$.
For an equation given over the function field, we clear denominators
and take the primitive part before measuring $D$ or specializing.

Let $G$ be the Galois group on the roots of $F$ over $K(\mathbf T)$.
Call $\mathbf t$ \emph{good} if the leading coefficient in $Y$ and
the $Y$-discriminant are both nonzero there. At a good parameter
the specialized group $G_{\mathbf t}$ is a subgroup of $G$ up to
conjugacy. We write $J\preceq H$ for containment in a conjugate of
$H$. A parameter is \emph{exceptional} if it fails to be good or if
$G_{\mathbf t}$ is a proper subgroup.

\begin{main}[Uniform Hilbert irreducibility]\label{thm:B}
Let $H<G$ be a proper subgroup of index $m$. For every box $I\subset K^n$,
\begin{equation}\label{eq:box}
 \#\{\mathbf t\in I:\mathbf t\text{ good},\
          G_{\mathbf t}\preceq H\}
          \ll_{D,n,b_0} N^{n-1+1/m}.
\end{equation}
There are $O_{D,n,b_0}(N^{n-1/2})$ exceptional parameters in $I$.
If $n=1$ and $I=a+h[N]$, the count in \eqref{eq:box} is
$O_{D,b_0,\varepsilon}(N^\varepsilon)$ for every $\varepsilon>0$
unless the fixed field of $H$ is $K(x)$ with $T=a+hf(x)$ for
some polynomial $f\in\Q[X]$ of degree $m$.
\end{main}

The constants are uniform in the field, the coefficients, the
subgroup and the box. In particular, the sparse alternative refers
to the coordinate $(T-a)/h$ determined by the progression.

Both exponents are sharp. For $Y^m-T_1$ over $\Q$, take $H$ to be
a root stabilizer. All points of $[N]^n$ with $t_1$ an $m$th power
contribute to \eqref{eq:box}. For $m=2$ this gives the order of
the total exceptional count.

In one parameter this answers Yasumoto's question uniformly for
fields of bounded degree. For instance, let $P,Q\in K[X]$ be
coprime with $0\le\deg Q<\deg P=d$. The pencil $P+TQ$ is irreducible
over $K(T)$ by primitivity and linearity in $T$. Outside
$O_{d,b_0}(\sqrt N)$ terms of any progression, $P+tQ$ has the full
generic group and is therefore irreducible. For $k$ one-parameter
equations as in Theorem~\ref{thm:B}, summing the bounds gives a
common nonexceptional positive integer $\ll_{D,b_0}k^2$.
The quadratic case of \eqref{eq:simul} shows this is sharp for
$D\ge2$. Hajdu proved that any symmetric bound in Szegedy's problem
must exceed $d/2$ for $d\ge2$ and asked whether it can be taken
linear in $d$ \cite[Theorem~2 and p.~367]{Haj}. Our estimates
leave this open.

\subsection{Background and method}
For a fixed thin set on the line, Serre's integral point argument
gives a square-root bound \cite[\S9.7]{MW}. In several parameters
over $\Q$ the classical sieve estimate is
$O_F(N^{n-1/2}\log N)$ \cite{Coh79,Cohen}, \cite[Ch.~13]{MW}.
Bonolis, Pierce and Woo \cite[Theorem~1.2 and \S\S3, 7]{BPW}
give a proof that avoids the difficulty with
\cite[Lemma~4.2(ii)]{Cohen}. See also
their survey \cite{Survey} and Zywina's group-dependent estimates
\cite{Zyw}. Castillo and Dietmann \cite[Theorem~1]{CD} obtained
the exponent $n-1+1/m+\varepsilon$ for a prescribed subgroup, with
a constant depending on the polynomial. For explicit dependence on
heights see D\`ebes and Walkowiak \cite{DW}, Paredes and Sasyk
\cite[Theorems~1.2--1.5]{PS} and
Cluckers et al.\ \cite[Theorem~1.10 and Corollary~1.11]{CDHNV}.
The one-parameter exponents $1/2$ and $1/m$ already occur in
\cite{PS} with logarithmic height factors. For bounds polynomial
in the degree and logarithmic height under GRH, see Tang, Wu
and Xu \cite{TWX}.

Our two arithmetic inputs are results of Alp\"oge, Anonymous and
Claude \cite{AAC}. We state the forms we need as \textup{(U)} and
\textup{(V)}. Sutherland \cite{U,V} gives the formal statements and
reports on their verification. For the truncated inequality see
also \cite[Theorem~A]{OAI}.

Section~\ref{sec:short} proves a bounded prime shift result from
\textup{(U)} alone, by counting common values of four translates.
It then reduces Theorem~\ref{thm:B} to counting rational points
above $[N]$ on a cover of the line. The key to the count in
\S\ref{sec:heights} is that \textup{(V)} charges a prime shared by
many coordinates only once. For example, a rational function
taking sufficiently many values in $[N]$ admits a choice of
coordinate in which its height is bounded by a power of $N$.
Only polynomial covers can contribute a positive power of $N$
to the count. Section~\ref{sec:shifts} identifies the relevant
covers for constant shifts and combines local congruences with
real interpolation to determine the sharp constant.

\smallskip
\noindent\emph{Formal verification.}
Theorems~\ref{thm:A} and~\ref{thm:B}, the estimate
\eqref{eq:individual} and its sharpness have been verified in
Lean~4.34.1. The source is available at
\begin{center}
\url{https://github.com/KhaiHoanMath/szegedy-hilbert-lean}\,.
\end{center}
For the checked revision
\href{https://github.com/KhaiHoanMath/szegedy-hilbert-lean/commit/d2c09b2bf416d8695bec91c2363f6e9ecafefc4a}{\texttt{d2c09b2}}, see
\href{https://github.com/KhaiHoanMath/szegedy-hilbert-lean/blob/d2c09b2bf416d8695bec91c2363f6e9ecafefc4a/Unrestricted.lean}{\texttt{Unrestricted.lean}}
and the \href{https://github.com/KhaiHoanMath/szegedy-hilbert-lean/blob/d2c09b2bf416d8695bec91c2363f6e9ecafefc4a/VERIFICATION.md}{verification record}.
The Lean proof uses two results from the proof export for
project~03 \cite{AAC,Export}. It applies the point count over $\Q$
and derives the height bound it needs from a logarithmic Jacobian
estimate on the graph $Y_i=X_i-1$.

\section{Covers and Hilbert irreducibility}\label{sec:short}
Throughout this section $[K:\Q]\le b_0$. The following result suffices
for the existence of a bounded shift.

\smallskip
\noindent\textbf{(U) Uniform Mordell} \cite{AAC,U}.
\emph{If $C/K$ is a smooth projective geometrically integral curve of
genus $g\ge2$, then
$\#C(K)\le B(b_0,g)$.}
\smallskip

Faltings \cite{Fal} proved finiteness for each curve.
For a fixed field Caporaso, Harris and Mazur \cite{CHM,CHMc} deduced
uniformity from Lang's conjecture. The bound of Dimitrov, Gao and
Habegger \cite{DGH} also involves the rank of the Jacobian.

In \texttt{UniformPoints} of~\cite{U} the points are sections
over $\operatorname{Spec} K$ and the genus is the
dimension of the space of rational differentials regular at every
point. Indeed the image of the differentials of a smooth local ring
in the function field consists of sums of $a\,db$ with $a,b$ in
that ring. Thus the intersection defining the space of forms is
$H^0(C,\Omega^1_{C/K})$.

\subsection{The quotient covers}\label{sec:quot}
Put $D_0=D!$ and $R=2D^2+D$. The product of the leading coefficient
of $F$ in $Y$ and its $Y$-discriminant is a nonzero polynomial
of degree at most $R$, by the resultant formula. Write $U$ for its
nonvanishing locus.
The splitting field defines a connected finite \'etale Galois
cover $X\to U$ with group $G$. Indeed the root scheme is finite
\'etale there and one may take a connected component of the scheme
of orderings of the roots. On specializing, the Galois action on
the fiber of orderings gives the decomposition group $G_{\mathbf t}$,
and its action on the distinct roots is faithful. For the quotient
$X_H=X/H$ one has
\begin{equation}\label{eq:coset}
 \#X_{H,\mathbf t}(K)=\#(G/H)^{G_{\mathbf t}}.
\end{equation}
Thus $G_{\mathbf t}\preceq H$ precisely when the quotient fiber
has a $K$-point. This is the usual thin-set description
\cite[Chapter~3]{Serre}. It works also when the splitting field
contains new constants. Indeed, a connected smooth quotient with
a $K$-point is geometrically integral. Its disjoint geometric
components are permuted transitively and the component of the point
is fixed.

For $n=1$ we need only quotients with a $K$-point. Complete each
of them to a smooth projective curve $C_H$. The map
$\pi_H:C_H\to\PP^1$ has degree $m=[G:H]\le D_0$ and at most $R$
finite geometric branch values.
In what follows a \emph{cover} is a nonconstant finite map
$\pi:C\to\PP^1$ with $C$ smooth, projective and geometrically
integral. Its poles are the distinct geometric points over infinity.
If $g=g(C)$ and there are $q$ poles, Riemann--Hurwitz gives total
ramification at finite values
\begin{equation}\label{eq:finite}
                 R_f=2g-2+m+q\ge m-1.
\end{equation}

\subsection{Four translates}
For squares the idea of counting common translates using
uniformity appears in Cilleruelo and Granville
\cite[proof of Theorem~2]{CG} and Shkredov and Solymosi
\cite[Lemma~6, (5)]{SS}. For general covers one must avoid
coincidences of finite branch values, as in Figure~\ref{fig:four}.

\begin{lemma}\label{lem:four}
Let $\pi$ have degree $m\ge2$ and at most $r$ finite geometric
branch values. For any nonempty finite $A\subset K$,
\[
       \#(A\cap\pi(C(K)))\ll_{m,r,b_0}|A-A|^{1-1/k}.
\]
One may take $k=4$ in all cases, $k=3$ if $m+q\ge4$, and $k=2$
if $g>0$ or $m+q\ge5$.
\end{lemma}
\begin{proof}
Write $\mathcal B$ for the set of finite geometric branch values.
Choose $h_1=0,h_2,\ldots,h_k$ so that the sets $\mathcal B-h_i$
are pairwise disjoint. Let $W$ be the normalization of the fiber
product of the maps $\pi-h_i$. Over $\overline K$ each Galois
closure meets the compositum of the preceding closures in an
extension of $\overline K(T)$ unramified away from infinity.
Riemann--Hurwitz forces this extension to be trivial. Thus $W$
is geometrically integral of degree $m^k$.
At a finite branch value all other maps are \'etale, so finite
ramification totals $km^{k-1}R_f$. There are at most $qm^{k-1}$
points over infinity, by projection to the first factor. It follows
that
\begin{equation}\label{eq:translate}
 2g(W)-2\ge m^{k-1}\big((k-1)(m+q)-2k+2kg\big)>0
\end{equation}
for the indicated choices. Also $2g(W)-2\le(kr+1)m^k$.

Delete the branch values from $A\cap\pi(C(K))$, leaving $M$ elements.
Choose an ordered $k$-tuple $(n_i)$ from them with
$n_i-n_j\notin\mathcal B-\mathcal B$ for $i\ne j$. At each step at
most $(k-1)r^2$ choices are forbidden. Unless $M\le2kr^2$, this gives
at least $(M/2)^k$ tuples. For fixed differences $h_i=n_i-n_1$,
each possible $n_1$ lifts to a $K$-point of $W$, since the product
is \'etale there.
By \textup{(U)} there are $O_{m,r,b_0}(1)$ such tuples for each of
at most $|A-A|^{k-1}$ difference vectors. This proves the lemma.
\end{proof}

Taking $A=a+h[N]$ gives $|A-A|=2N-1$. Sum over at most $2^{D_0}$
proper subgroups, and restore the at most $R$ excluded values. We
have proved the following consequence of \textup{(U)} alone.

\begin{corollary}\label{cor:four}
For $n=1$ there are $O_{D,b_0}(N^{3/4})$ exceptional terms in any
progression $a+h[N]$. In particular, if $P,Q\in K[X]$ are coprime
with $0\le\deg Q<\deg P=d$, there is a prime $p\ll_{d,b_0}1$ such
that $P+(a+hp)Q$ is irreducible over $K$ and has the full generic
Galois group.
\end{corollary}

Indeed, the number of prime indices in $[N]$ eventually exceeds
the number of exceptions. Taking $a=0$ and $h=1$ gives a prime shift.

For existence of a bounded positive integer alone, the substitution
of \cite{DW} works with exponent five. Choose a good $a\in\{0,\ldots,R\}$.
The geometric Galois closure of each relevant quotient is unramified
at $a$, hence disjoint from $T=a+u^5$, totally ramified there.
Finite ramification is repeated five times, so the new genus $g'$
satisfies $2g'-2\ge-2m+5(m-1)>0$ for $m\ge2$. It is bounded in terms
of $D$ by the branch count. Thus \textup{(U)} leaves only
$O_{D,b_0}(1)$ exceptional positive integers $u$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.85cm,y=.57cm,>=Stealth,font=\small]
 \foreach \h/\y in {0/3,1/2,3/1,6/0}{
  \draw[ink!60] (-8.6,\y)--(3.7,\y);
  \node[anchor=east] at (-8.75,\y) {$h=\h$};
  \foreach \z in {-2,2}{
    \draw[sea!32,densely dotted] (\z-\h,\y)--(\z-\h,-.76);
    \fill[sea] (\z-\h,\y) circle (2.4pt);
  }
  \draw[ochre,fill=white,line width=.9pt] (3.7,\y) circle (2.4pt);
 }
 \foreach \z in {-8,-5,-4,-3,-2,-1,1,2}
    \node[below,font=\scriptsize] at (\z,-.73) {$\z$};
 \node[below] at (3.7,-.73) {$\infty$};
\end{tikzpicture}
\caption{The four maps $x^3-3x-h$. The finite branch values
$-2-h,2-h$ are distinct across the rows. All four maps ramify
over infinity, where the proof uses only a bound on the number
of poles.}\label{fig:four}
\end{figure}

\subsection{The rational counting problem}
For a cover $\pi:C\to\PP^1$ over $K$ and a progression $I$ in $K$ put
\[
          B_K(\pi,I)=\#\{P\in C(K):\pi(P)\in I\}.
\]
This counts points, including distinct points of the same fiber.
We call $\pi$ a \emph{polynomial cover} if there is a $K$-coordinate
on $C\simeq\PP^1$ in which $\pi$ is a polynomial. For a curve of genus
zero with a $K$-point this is equivalent to having one geometric pole.

The following proposition is proved in \S\ref{sec:heights}.

\begin{proposition}\label{prop:q}
For a cover $\pi$ over $\Q$ of degree $m\ge2$ and genus $g$,
and any rational progression $I$ of length $N$, we have
\[
                    B_\Q(\pi,I)\ll_{m,g}N^{1/m}.
\]
Unless $\pi$ is a polynomial cover, for every $\varepsilon>0$ we have
\begin{equation}\label{eq:np}
                   B_\Q(\pi,I)\ll_{m,g,\varepsilon}N^\varepsilon .
\end{equation}
\end{proposition}

\smallskip\noindent\emph{Passage to number fields.}
We show that the first bound holds over $K$ as well, with an extra
dependence on $b_0$. The second holds unless $\pi_I=(\pi-a)/h$ is
$K$-isomorphic over the base to a polynomial over $\Q$.

Remove infinity and all branch values of the conjugates of $\pi_I$
from the rational line, giving an open $U$. Over $U$ take the product
of the conjugate covers, one for each embedding $K\hookrightarrow
\overline\Q$. This finite \'etale scheme descends to $\Q$ by permutation
of the factors. Equivalently it is the restriction of scalars along
$U_K/U$. A $K$-point above an integer of $U$ is exactly a rational
point of the product above that integer.

Every geometric component containing such a point is defined over
$\Q$, since the components are disjoint. Its smooth completion $W$
has degree $m'$ between $m$ and $m^{b_0}$ over the base, by projection
to any factor. Its genus is bounded in terms of $m,g,b_0$ since its
branch values are among those removed. Summing the rational bound
of Proposition~\ref{prop:q} over the components gives the bound for $B_K(\pi,I)$.
The omitted fibers cost $O_{m,g,b_0}(1)$ points.

For the stronger estimate \eqref{eq:np}, suppose a component $W$
is a polynomial cover. Fix a generator of inertia at infinity
in a common geometric Galois closure. It acts on the $m'$ sheets
of $W$ as a single cycle. Projection onto each conjugate cover is
surjective on sheets, so the same generator acts there as an
$m$-cycle. A tuple in the product of these cycles has period $m$.
Thus $m'=m$. Projection to the factor for the given embedding of $K$
is defined over $K$, since every automorphism of $\overline\Q$
fixing $K$ preserves that factor and the projection. This
degree-one map extends to an isomorphism of smooth completions.
Thus $\pi_I$ is $K$-isomorphic over the target to the polynomial
map on $W$ defined over $\Q$.

\subsection{Parallel lines}
A coordinate line may split a connected cover. We choose a direction
in which the excluded hypersurface projects finitely.

\begin{lemma}\label{lem:lines}
Let $U\subset\A^n_K$, $n\ge2$, be the complement of the zero set
of a squarefree polynomial $D$ of positive degree $r$. Let
$Y\to U$ be a geometrically connected finite \'etale cover.
There are integers $0\le c_i\le r$ and a nonzero polynomial
$\delta$ of degree at most $2r^2$ in $n-1$ variables such that
on every line
\[
       (T_1,\ldots,T_n)=(z_1+c_1u,\ldots,z_{n-1}+c_{n-1}u,u),
                  \qquad \delta(\mathbf z)\ne0,
\]
the restriction over $U$ is geometrically connected.
\end{lemma}

\begin{proof}
For the top form $D_r$ choose $\mathbf c$ on the indicated grid
with $D_r(\mathbf c,1)\ne0$, by interpolation. In the new coordinates
$D$ is monic in $u$ after division by this constant. Its discriminant
$\delta(\mathbf z)$ is nonzero by squarefreeness and has the asserted
degree by the resultant formula.

Embed $K$ in $\C$ and put $V=\{\delta\ne0\}$. Over $V(\C)$ the
projection of $U(\C)$ is a locally trivial bundle of lines punctured
at $r$ points. Indeed, locally the roots move in disjoint disks,
and homeomorphisms supported on those disks carry the initial roots
to the moving ones. The inclusion of the part over $V$ into $U(\C)$
induces a surjection on $\pi_1$, since paths can be perturbed off a proper
complex hypersurface relative to their endpoints. There is a
continuous section over \emph{all} of $\C^{n-1}$. For the monic
polynomial $u^r+\sum_{j<r}a_j(\mathbf z)u^j$ take
$u=2+\sum_j |a_j(\mathbf z)|$.

Fix a base point on the section above $\mathbf z\in V(\C)$.
By the homotopy exact sequence, the fundamental group of the part
over $V$ is generated by the fiber group and the image of the
section. Every loop in the latter contracts in $U(\C)$ by the global
section. Hence the punctured line surjects on $\pi_1(U(\C))$.
Its monodromy on the sheets is transitive since $Y(\C)$ is
connected. Since geometric connectedness can be checked over $\C$,
this proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By an affine change of variables take $I=[N]^n$. By \eqref{eq:coset}
we may suppose $X_H$ has a $K$-point and hence is geometrically
integral. For $n=1$ both estimates for $H$ follow from the extension
of Proposition~\ref{prop:q} to $K$.

For $n\ge2$ the excluded polynomial is nonconstant, since
$\C^n$ is simply connected and $m>1$. Apply Lemma~\ref{lem:lines}
to its squarefree part, of degree $r\le R$. Lines meeting the grid
have integral $\mathbf z$ with $|z_i|\le(r+1)N$. Only
$O_{D,n}(N^{n-2})$ satisfy $\delta=0$, by induction on the number
of variables. They account for $O_{D,n}(N^{n-1})$ parameters.
On each of the $O_{D,n}(N^{n-1})$ remaining lines the completed
cover has degree $m$ and bounded genus, since it branches over at
most $r+1$ points. The bound over $K$ gives $O_{D,b_0}(N^{1/m})$
choices of $u\in[N]$, proving \eqref{eq:box}. In all dimensions,
sum over proper subgroups, each of index at least two, and add the
$O_{D,n}(N^{n-1})$ zeros of the excluded polynomial.
\end{proof}

\section{Rational points above a progression}\label{sec:heights}
For Proposition~\ref{prop:q} replace $\pi$ by $(\pi-a)/h$, so the
progression is $[N]$. By \textup{(U)} we need consider only curves
of genus zero or one with a rational point.

\subsection{A consequence of the truncated height inequality}
We use absolute logarithmic Weil heights, with the sup norm on
homogeneous coordinates. For a tuple $\mathbf z=(z_1,\ldots,z_k)$
in a number field $F$ let $\mathcal S_F(\mathbf z)$ consist of the
finite primes of $F$ at which at least one coordinate specializes
to $0,1$ or $\infty$.

\smallskip
\noindent\textbf{(V) Truncated inequality on a product of lines}
\cite{AAC,V}.
\emph{For $k,l\ge1$ there is a proper closed subset
$Z_{k,l}\subset(\PP^1)^k$ such that, if
$\mathbf z\in(\overline\Q\setminus\{0,1\})^k$ lies outside
$Z_{k,l}$ and $F=\Q(\mathbf z)$ has degree at most $l$, then}
\begin{equation}\label{eq:extV}
 \frac12\sum_{i=1}^k h(z_i)
  \le\frac{\log|\disc F|+\sum_{\mathfrak p\in\mathcal S_F(\mathbf z)}
                  \log\mathrm N\mathfrak p}{[F:\Q]}+O_{k,l}(1).
\end{equation}

We explain how \eqref{eq:extV} follows from the first clause of
\texttt{VojtaBothDegrees} in \cite{V}, using the notation of
\cite{Voj}. On $(\PP^1)^k$ over $\Q$ take the simple normal
crossings divisor consisting of the $3k$ coordinate divisors at
$0,1,\infty$. The sum $A$ of the infinity divisors is ample, and
the log canonical class is $A$. Take $\varepsilon=1/2$ and omit only
the infinite place. At $[u:v]$, write
$L_w=\log\max(\|u\|_w,\|v\|_w)$ with the local degree included
in the norm. Use the local functions
\[
      L_w-\log\|v\|_w,\qquad
      3L_w-\log\|uv(u-v)\|_w
\]
for infinity and the three points, and $-2$ times the first for
the canonical divisor. Sum over the factors. On either standard
affine chart, adding the log norm of the local equation leaves
$1,3$ or $-2$ times $\log^+\|x\|_w$ in the chart coordinate $x$.
This also verifies the uniform local bound in
\texttt{IsWeilFunction} of \cite{V}. On a product chart with
coordinate bounds indexed by $N$ in that definition we may take
$N'=N^{3k}$. The product formula gives global heights
$\sum_i h(z_i)$, $3\sum_i h(z_i)$ and $-2\sum_i h(z_i)$,
respectively. At a finite prime $\mathfrak p$, take primitive local
coordinates. The boundary term is zero off the boundary and a
positive integral multiple of $\log\mathrm N\mathfrak p$ on it.
Truncating the \emph{sum} over all factors at
$\log\mathrm N\mathfrak p$ therefore charges the prime just once.

We shall use a simple grid argument twice. Any set $S$ of more than
$c(k,l)$ distinct algebraic numbers contains $k$ elements forming a
tuple outside $Z_{k,l}$, with no repetitions. Indeed, multiply
a nonzero equation for the exceptional set on the affine chart
by the Vandermonde polynomial. This product cannot vanish on
$S^k$ if $|S|$ exceeds its degree in each variable.

\subsection{Normalizing a rational function}
Write $f=[A:B]$ for a rational function over $\Q$ of degree $m\ge1$,
where $A,B$ are coprime binary forms of degree $m$ with integer
coefficients, primitive as a pair. Let $H(f)$ be their maximum
absolute coefficient and $h(f)=\log H(f)$.

\begin{lemma}\label{lem:normalize}
There is a constant $C_m$ such that, if $f(\PP^1(\Q))$ contains
more than $C_m$ distinct integers in $[N]$, a rational projective
change of the source gives
\[
                   H(f)\le (2N)^{C_m}.
\]
If $f$ is a polynomial the change can be taken affine.
\end{lemma}
\begin{proof}
Select rational preimages of three distinct integers in $[N]$ and use them as
$0,1,\infty$ on the source. For a polynomial use just two and keep the pole at
infinity. Continue to denote the resulting map by $f$. Thus the images of our three
base points have height at most $\log N$, and any further selected value is different
from them.

Choose one preimage of each remaining represented integer in $[N]$.
For any $2m+1$ of these $x_j$, with images $n_j$, interpolation gives
\begin{equation}\label{eq:height}
 h(f)\le m\sum_{j=1}^{2m+1}h(x_j)+(2m+1)\log N+O_m(1).
\end{equation}
In fact the linear equations $A(x_j)-n_jB(x_j)=0$ on the $2m+2$ coefficients have
rank $2m+1$. Two solutions have identically zero cross product by the degree bound,
and coprimality of the given pair forces proportionality. Use the maximal minors with
primitive integral coordinates for the $x_j$ to obtain \eqref{eq:height}.

Put $c=1/(2m(2m+1))$. If $h(f)$ exceeds a sufficiently large
multiple of $\log(2N)$, then \eqref{eq:height} shows that at most
$2m$ of the remaining preimages can have $h(x)<ch(f)$. Fix $k$
with $kc/2>2m+1$. If sufficiently many preimages remain, the grid
argument gives a tuple $(x_1,\ldots,x_k)$ outside $Z_{k,1}$
with $h(x_i)\ge ch(f)$ for every $i$.

Away from primes dividing $\Res(A,B)$, the map has good reduction. If $x_i$ reduces
to any of $0,1,\infty$, then $n_i$ reduces to the corresponding image. A finite
integer cannot reduce to infinity. Each finite base image therefore contributes
primes dividing a nonzero difference of absolute value at most $N$. Since the
resultant is homogeneous of degree $m$ in each form, \eqref{eq:extV} with $l=1$
yields
\[
 \tfrac12 kc h(f)\le\log|\Res(A,B)|+3k\log N+O_k(1)
         \le 2m h(f)+3k\log N+O_{k,m}(1).
\]
This proves the claimed bound in all cases.
\end{proof}

Under the hypothesis of the lemma, the normalized rational preimages of \emph{every}
integer in $[1,N]$ have height $O_m(\log(2N))$. This follows from the rational root
theorem applied to $A-nB$, removing initial or final zero coefficients if needed.

\smallskip\noindent\emph{Two or more poles.}
Suppose the denominator has at least two distinct geometric zeros.
We prove \eqref{eq:np}. If Lemma~\ref{lem:normalize} does not apply,
there are at most $mC_m$ points. Otherwise, in the resulting chart
$f=[A:B]$, the coefficients and the coprime integral coordinates
$[x:y]$ of every relevant argument are bounded in absolute value by
$(2N)^{O_m(1)}$. Put $\Delta=|\Res(A,B)|\ne0$. For $A(x,y)=nB(x,y)$,
\[
                      0\ne B(x,y)\mid\Delta.
\]
Indeed the homogeneous resultant identities put $\Delta x^{2m-1}$ and $\Delta y^{2m-1}$ in
the ideal generated by the two evaluations, and $x,y$ are coprime.

Over the splitting field $L$ of $B$, of degree at most $m!$, write
$B=aY^{m-h}\prod_{j=1}^h(X-\theta_j Y)$ with $h\ge1$. The forms
$aX-a\theta_j Y$ and, if $h<m$, $Y$ have integral coefficients of
size $(2N)^{O_m(1)}$ at every embedding, by the root bound.
Their product with multiplicities is $a^{h-1}B$. The values of
any two nonproportional such forms therefore determine $x,y$ and
divide $D_1=|a|^{h-1}\Delta$ in $\mathcal O_L$.

There are $N^{o_m(1)}$ ideal divisors of $(D_1)$. Indeed each
$p^e\parallel D_1$ gives at most $[L:\Q]$ primes with exponents
at most $e[L:\Q]$, so the ordinary divisor bound suffices.
For each ideal, the generators under consideration have logarithmic absolute
values $O_m(\log(2N))$ at all embeddings, using the nonzero
integral norm for the lower bounds. Their ratios are units.
Distinct log vectors are separated by a positive constant depending
only on $m$, since Northcott's theorem bounds the height of
nontorsion units of bounded degree away from zero. The number of
roots of unity is also uniformly bounded. Packing the vectors in
this box gives $(\log(2N))^{O_m(1)}$ generators per ideal,
proving \eqref{eq:np}.

\subsection{An elliptic source}\label{sec:elliptic}
We prove \eqref{eq:np} for $g=1$. In the classical reduction of
Siegel's theorem to the unit equation, one takes square roots of
the three factors of a Weierstrass cubic and considers their sums
and differences \cite[proof of Theorem~4.21]{Baker}. Two ratios
suffice here. Together they recover both the point's abscissa and
the parameter of the curve. The latter is essential because the curve
can vary with $N$.

Choose a pole of $\pi$ as origin and write $C$ in Legendre form
\[
                  y^2=x(x-1)(x-\lambda),\qquad \lambda\ne0,1.
\]
We can do this over a field of degree at most $12m$. The pole has
degree at most $m$, and it then suffices to split a Weierstrass
cubic and adjoin a square root \cite[Ch.~III, \S1]{EC}.
Discard the at most three integers lying under points with $y=0$.
Above each remaining represented integer $n_i\in[N]$ choose one
rational point $P_i$. It suffices to count these representatives,
since a fiber contains at most $m$ points. Order them by increasing
height of $x_i=x(P_i)$, allowing ties. Each abscissa occurs at most
twice. We may suppose that the list is as long as required in terms
of $m,\varepsilon$.

\smallskip\noindent\emph{The field and the equation.}
Put $J=(m+2)^2+1$ and
\[
 H=1+\log(2N)+h(\lambda)+h(x_J),\qquad
 L=\Q(\lambda,x_1,\ldots,x_J,y(P_1)).
\]
Then $[L:\Q]\le12m$ and $\log|\disc L|\ll_m H$.
Indeed all the displayed generators have height $O_m(H)$.
A bounded integral linear combination separates their conjugate
tuples, by avoiding finitely many hyperplanes on a grid. Multiply
this primitive element by the leading coefficient of its primitive
minimal polynomial to make it integral, still of height $O_m(H)$.
The discriminant of its power basis gives the assertion.

Both $x$ and $y$ are defined over $L$. A conjugate of $x$ over $L$
agrees with $x$ at the first $J$ rational points. Two distinct
functions of degree two can agree at most four times, by pulling back
the diagonal on $\PP^1\times\PP^1$. Now $y$ is fixed up to sign,
and $y(P_1)\ne0$ determines the sign.

Put $T=\pi$. The function $x$ is integral over $L[T]$, since its
only pole lies above infinity and $\pi$ is finite. Its minimal
polynomial $B(X,T)$ over $L(T)$ is thus monic in $X$ with coefficients
in $L[T]$. It has bidegree $(u,v)$ with $u\le m$ and $v\le2$, by the
degrees of the two projections of the image of $(x,\pi)$. Its
coefficients have height $O_m(H)$. Indeed, interpolate in this
bidegree at the pairs $(x_i,n_i)$ for $i\le J$. Any other equation
of bidegree at most $(u,v)$ vanishing there contains the image curve,
since otherwise the intersection number is at most $2uv<J$.
The kernel is therefore one-dimensional. Signed maximal minors of
a maximal set of independent rows give coordinates of height
$O_m(H)$. Monic normalization gives the claim.

\smallskip\noindent\emph{Two units.}
Let $S$ consist of $2$, the rational primes ramified in $L$ and
the primes at which some coefficient of $B$ is nonintegral or one
of $\lambda,1-\lambda$ is a nonunit at some place above the prime.
By the preceding bounds,
\begin{equation}\label{eq:Ssize}
                      \sum_{p\in S}\log p\ll_m H .
\end{equation}
All $x_i$ are integral away from $S$ since $B(x_i,n_i)=0$.
For each $i$ choose square roots
\[
                 a_i^2=x_i,\qquad b_i^2=x_i-1,\qquad c_i^2=x_i-\lambda .
\]
Outside $S$ at most one of these radicands has positive valuation,
and their product is $y(P_i)^2$ with $y(P_i)\in L$. All three valuations are even.
Consequently the extensions obtained by adjoining any of these
square roots are unramified there, since the residue characteristic
is odd.

Suppressing the index, put
\[
 z=\frac{a+b}{a+c},\qquad w=\frac{a-b}{a+c}.
\]
The products $(a+b)(a-b)$, $(a+c)(a-c)$, $(b+c)(b-c)$ equal
$1,\lambda,\lambda-1$. All factors are integral away from $S$,
so $z,w,1-z,1-w$ are units there. Moreover,
\begin{equation}\label{eq:recover}
            x=\frac{(z+w)^2}{4zw},\qquad
            \lambda=\frac{z+w-1}{zw}.
\end{equation}
For fixed $\lambda$ either coordinate determines the other, since
$w=(z-1)/(\lambda z-1)$ and $z\ne1$. Each occurs at most twice.

\smallskip\noindent\emph{Absorbing the height of the curve.}
For any $k$ indices the field $F$ generated by the corresponding
$z_i$, or by the corresponding $w_i$, has degree at most $[L:\Q]8^k$
and is unramified outside $S$, since these local unramified
extensions are closed under composita and subfields. We have
\[
 \frac{\log|\disc F|}{[F:\Q]}\le\sum_{p\in S}\log p+O_{m,k}(1).
\]
Indeed the different exponent for ramification index $e$ is at most
$e-1+e\,v_p(e)$ \cite[Ch.~III, \S6, Remark~1 after Prop.~13]{Local}.
After normalization the excess over one at $p$ is at most
$\lfloor\log_p[F:\Q]\rfloor$, which vanishes for $p>[F:\Q]$.
Each $p\in S$ also contributes at most $\log p$ to the normalized
truncated count. Taking $l=12m\cdot8^k$ in \eqref{eq:extV} and
using \eqref{eq:Ssize} gives
\[
             \sum_{j=1}^k h(z_{i_j})\le C_m H+O_{m,k}(1)
\]
for every such tuple outside $Z_{k,l}$, and likewise for $w$.
The coefficient $C_m$ of $H$ is independent of $k$.

Apply the grid argument separately to the $z_i$ and the $w_i$.
Since each value occurs at most twice, all but $O_{m,k}(1)$ indices
satisfy
\[
            \max\{h(z_i),h(w_i)\}\le C_m H/k+O_{m,k}(1).
\]
Indeed, too many violations in either list would give a tuple
outside $Z_{k,l}$ contradicting the sum bound. From \eqref{eq:recover},
$h(x_i)+h(\lambda)\le5(h(z_i)+h(w_i))+O(1)$.
Fix $k>20C_m$ and take a surviving index $i\ge J$. Then
$h(x_J)+h(\lambda)\le H/2+O_m(1)$, so $H\ll_m\log(2N)$.

Now increase $k$ in terms of $m$ and any $\delta>0$. Apart from
$O_{m,\delta}(1)$ indices we have
$h(z_i)\le\delta\log(2N)+O_{m,\delta}(1)$. The individual degrees
are at most $b=8[L:\Q]$, independently of $k$. There are
$O_b(\exp(b(b+1)Y))$ numbers of degree at most $b$ and height at
most $Y\ge0$, by bounding the coefficients of their primitive minimal
polynomials. Taking $\delta$ sufficiently small and using the
multiplicity bound proves \eqref{eq:np} for genus one.

\subsection{Polynomial covers}\label{sec:poly}

We finish the proof with the case of one pole on the line. Here we
keep the leading constant, which will enter Theorem~\ref{thm:A}.
Let $f\in\Q[X]$ have degree $d\ge2$. For an ordered progression
$I=a+h[N]$ put $f_I=(f-a)/h$. Let $\lambda_\infty$ be Lebesgue
measure and normalize additive Haar measure by $\lambda_p(\Z_p)=1$.
Define
\begin{equation}\label{eq:volume}
 \Vol_I(f)=
 \lambda_\infty\{x\in\R:1\le f_I(x)\le N\}
 \prod_p\lambda_p\{x\in\Q_p:f_I(x)\in\Z_p\}.
\end{equation}
Almost every finite factor is one, since outside finitely many primes
$f_I$ is integral with unit leading coefficient. This volume is
unchanged by reversing the progression or making a rational affine
change of the argument, the latter by the product formula.
For $N=1$ the real factor is zero.

For an integral polynomial $H$ let $\rho(H,M)$ count its roots modulo
$M$, with $\rho(H,1)=1$. Put
\begin{equation}\label{eq:constant}
 \kappa_d=\max_{A,M,H}
 \frac{\rho(H,M)}{M^{1-1/d}A^{1/d}},
 \qquad \ch_d=2^{2-2/d}\kappa_d .
\end{equation}
Here $M\ge1$ is an integer, $H\in\Z[X]$ has degree $d$ and leading
coefficient $A>0$,
and for each $p^e\parallel M$ the reduction of $H$ modulo $p$ is
nonzero and the solutions modulo $p^e$ occupy at least two classes
modulo $p$. The last condition removes dilations of the argument.

\begin{proposition}\label{prop:vol}
The maximum in \eqref{eq:constant} is finite and effectively
computable. Uniformly in $f$ and $I$,
\begin{align}
 B_\Q(f,I)&=\Vol_I(f)+O_{d,\varepsilon}(N^\varepsilon),
                                      \label{eq:volcount}\\
 \Vol_I(f)&\le\ch_d(N-1)^{1/d},\qquad
 B_\Q(f,I)\le\ch_d N^{1/d}+O_d(1).    \label{eq:upper}
\end{align}
\end{proposition}

\begin{proof}
Replace $f$ by $f_I$ and, if needed, by $N+1-f_I$ to make its
leading coefficient positive.

\smallskip\noindent\emph{Normalizing the integral arguments.}
If a finite local set is empty, both the volume and the count
are zero. Suppose henceforth that all are nonempty. Write the
polynomial as $H_0/M_0$ in lowest terms and let $a_0$ be the leading
coefficient of $H_0$. Substituting $X/a_0$ for the argument makes
every local integral-value set a subset of $\Z_p$. Indeed if
$f(x)\in\Z_p$ then $a_0x$ satisfies a monic integral equation obtained
from $H_0(x)-M_0 f(x)=0$. The resulting local sets are compact open
and equal $\Z_p$ almost everywhere. By the Chinese remainder theorem
their simultaneous integer solutions are dense in each local set.
Translate one such integer to zero and divide the arguments by the
positive gcd of all their differences. In the new coordinate each
local set lies in $\Z_p$ and meets at least two classes modulo $p$.
This follows by density and the definition of the gcd. We have
therefore reached a representation
\[
                  f=H/M
\]
in lowest terms satisfying the conditions of \eqref{eq:constant}.
Every rational argument giving an integer is now integral. The finite product in
\eqref{eq:volume} is
$\rho(H,M)/M$.

If there are more than $C_d$ distinct values in $[N]$, begin this
procedure in the affine coordinate of Lemma~\ref{lem:normalize}.
Then $a_0,M_0$ and the coefficients of $H_0$ are at most
$(2N)^{O_d(1)}$ in absolute value. We may translate by one of the
arguments giving a value in $[N]$, and the gcd divides a nonzero
difference of two such arguments. The rational root bound after
Lemma~\ref{lem:normalize} thus gives
\begin{equation}\label{eq:bounded}
                     AM\le(2N)^{O_d(1)} .
\end{equation}

\smallskip\noindent\emph{The finite places.}
At $p^e\parallel M$ the Gauss norm of $H$ is one. Factoring over
$\overline{\Q}_p$ and using multiplicativity of that norm gives,
for $x\in\Z_p$,
\[
       v_p(H(x))=\sum_{\alpha}v_p(x-\alpha),
\]
where the sum is over the integral roots with multiplicities and $v_p(0)=\infty$.
The remaining roots contribute zero after Gauss normalization.
Each class modulo $p$ containing a solution modulo $p^e$ is the
reduction of an integral root. Since two distinct classes contain
solutions, at most $d-1$ integral roots lie over any one class.
Thus every solution lies within $p^{-e/(d-1)}$ of a root. Each
such ball meets $\Z_p$ in at most one class modulo
$p^{\lceil e/(d-1)\rceil}$. Multiplying the resulting local bounds gives
\begin{equation}\label{eq:gap}
 \frac{\rho(H,M)}{M^{1-1/d}A^{1/d}}
       \le \frac{d^{\omega(M)}}{M^{1/(d(d-1))} A^{1/d}} .
\end{equation}
This tends to zero as $AM\to\infty$ for fixed $d$. The cutoff is
effective since $d^{\omega(M)}\le d^{\lfloor d^{1/\eta}\rfloor}M^\eta$
for any $\eta>0$, by separating the primes at $d^{1/\eta}$.
The choice $A=M=1$ gives one, and for fixed $A,M$ only the other
coefficients modulo $M$ matter.

In fact the local solution set is a disjoint union of at most
$d$ balls, possibly of different radii. Given $x\in\Z_p$, choose an integral root $\alpha$
nearest to $x$ and put $t=v_p(x-\alpha)$. Then
\[
 v_p(H(x))=\sum_\beta\min\{t,v_p(\alpha-\beta)\}.
\]
The ultrametric inequality gives equality here because $\alpha$
was nearest. For each $\alpha$ the condition that the right side
be at least $e$ defines a ball about $\alpha$, whose intersection
with $\Z_p$ is empty or a ball. Every point of this ball is a
solution by the ultrametric inequality even if a different root is
nearer. Keeping maximal balls proves the assertion. The Chinese
remainder theorem now gives at most $d^{\omega(M)}$ disjoint
integer progressions of total density $\rho(H,M)/M$.

\smallskip\noindent\emph{The real place.}
The set $E=f^{-1}([1,N])\subset\R$ is a union of at most $d$
intervals, allowing singletons. Its length satisfies the sharp
polynomial sublevel estimate
\begin{equation}\label{eq:real}
             |E|\le 2^{2-2/d}\big((N-1)M/A\big)^{1/d}.
\end{equation}
For clarity we recall the interpolation proof
\cite[Lemma~1]{Rogers}. If $|E|=l>0$, transport the $d+1$ extrema
of the Chebyshev polynomial $T_d(2X/l-1)$ on $[0,l]$ to the
corresponding length quantiles of $E$, using its extreme endpoints.
Pairwise distances can only increase. Interpolate
$H-M(N+1)/2$ there. The sum of the reciprocal absolute products
of node differences is at most $2^{2d-1}/l^d$, since on the original
nodes the alternating signs give exactly the leading coefficient
of the Chebyshev polynomial. Thus $A\le M(N-1)2^{2d-2}/l^d$.

\smallskip\noindent\emph{Uniformity of the error.}
Counting each progression in each interval gives
\[
 B_\Q(f,I)=|E|\,\rho(H,M)/M+O_d(d^{\omega(M)}).
\]
Here and in the rest of the proof the left side denotes the original
count before the changes of variables. The main term is
\eqref{eq:volume}. When \eqref{eq:bounded} holds, the error is
$O_{d,\varepsilon}(N^\varepsilon)$. Otherwise there are at most
$dC_d$ points, and the only issue is to bound the volume. For
$M\le(2N)^{2(d-1)}$ the same error estimate applies. For larger
$M$ combine \eqref{eq:gap} and \eqref{eq:real} with
$\eta=1/(2d(d-1))$ to get $\Vol_I(f)\ll_d1$.
This proves \eqref{eq:volcount} in every case.

The volume bound in \eqref{eq:upper} is immediate. To obtain bounded
additive error in the upper bound for points, take $AM$ so large in
\eqref{eq:gap} that the right side is at most $1/2$. The resulting
saving absorbs the error in \eqref{eq:volcount} with
$\varepsilon=1/(2d)$ for all sufficiently large $N$. For bounded
$AM$ the original progression count has bounded error.
\end{proof}

This completes the proof of Proposition~\ref{prop:q}. Indeed, the
polynomial case follows from \eqref{eq:upper}, and in all other
cases we can take $\varepsilon=1/m$ in \eqref{eq:np}.

The bound in \eqref{eq:np} cannot be replaced by a fixed power of
$\log N$. Let $M$ be the product of the first $k$ primes. At the
positive divisors of $M$ the two-pole map $x+M/x$ takes $2^{k-1}$
distinct values in $[M+1]$, since only complementary divisors
coincide. Now $\log M\sim k\log k$. For a related example on a conic
with conjugate poles see \cite[Theorem~1.6 and Example~7.1]{Survey}.

\section{Reducible shifts}\label{sec:shifts}
Fix $P\in\Q[X]$ of degree $d\ge2$. Let $G$ be the Galois group
of $P(X)-T$ over $\Q(T)$, acting on the roots. Denote by
$\mathcal H_P$ the set of intransitive subgroups $H\le G$ whose
quotient in \S\ref{sec:quot} is a polynomial cover over $\Q$.
Write $f_H$ for the resulting polynomial in a rational coordinate
with the pole at infinity. Put
\[
             \mathcal E_P=\bigcup_{H\in\mathcal H_P} f_H(\Q).
\]
For every progression $I$ in $\Q$ of length $N$,
\begin{equation}\label{eq:profile}
 \mathcal E_P\subseteq\mathcal R_P,\qquad
 \#\big((\mathcal R_P\setminus\mathcal E_P)\cap I\big)
                     \ll_{d,\varepsilon} N^\varepsilon .
\end{equation}
Indeed, over the fixed field of $H$ the roots split into at least
two orbits. The corresponding factors of $P(X)-f_H(Y)$ can be
taken monic in $X$ after dividing by the leading coefficient of $P$.
Their coefficients lie in $\Q[Y]$ by integrality, so their degrees
persist at every rational $Y$. Conversely, off the discriminant
locus reducibility is equivalent to intransitivity. Apply
\eqref{eq:coset} and \eqref{eq:np} to the remaining quotients with
rational points. Their number, degrees and genera are bounded in
terms of $d$.

\subsection{The cycle at infinity}
A polynomial $U$ with $P=U\circ V$ over $\Q$ is called an outer
factor. Inertia at infinity acts on the roots as a $d$-cycle $\tau$.
Label the roots by $\Z/d\Z$ so that $\tau$ adds one.
A $G$-invariant partition into $r$ blocks must consist of the
residue classes modulo $r$, by invariance under $\tau$.
Such partitions correspond to outer factors of degree $r$, up to
affine change of argument. Indeed, the associated intermediate
field between $\Q(P)$ and $\Q(X)$ is rational by L\"uroth's theorem.
The intermediate curve has a single rational point above infinity,
so a coordinate with that pole makes both maps polynomials.
Refinement of partitions gives composition of the corresponding
maps. In particular, if $r\mid t$ and both outer degrees occur,
the degree-$t$ factor is a composition with the degree-$r$ factor
on the left.

The next observation isolates the part of the polynomial
factorization problem needed for Theorem~\ref{thm:A}.

\begin{lemma}\label{lem:cycle}
Let $H\in\mathcal H_P$ and $m=[G:H]$. Then $m\mid d$ and $P$
has an outer factor $U$ of some degree $r>1$ dividing $m$.
If $m$ is odd or $m=2$, one can choose $U$ so that $f_H=U\circ W$
over $\Q$.
\end{lemma}

\begin{proof}
Since $f_H$ is a polynomial, the inertia generator $\tau$ acts
transitively on $G/H$. Thus $m\mid d$. Choose a nonempty proper
$H$-invariant subset $S$ of the roots. Its $G$-orbit is a quotient
of $G/H$ and therefore consists of
$r$ distinct translates under $\tau$, where $1<r\mid m$.
Two roots have identical membership in all these translates exactly
when their difference is a period of $S$, that is, when they agree
modulo $r$. This gives a $G$-invariant partition into $r$ blocks
and hence the factor $U$.

It remains to show that $H$ fixes a block in the indicated cases.
This suffices by Galois correspondence, since the fixed field of
that block stabilizer embeds in the fixed field of $H$. The resulting
map between the intermediate lines is polynomial by uniqueness of
the pole. For $r=2$ the subset $S$ is itself a block.

Suppose $r$ is odd. Write $D\subset\Z/r\Z$ for the blocks in $S$.
The group $G$ contains an element conjugating $\tau$ to $\tau^{-1}$.
Indeed, realize the splitting field in
$\overline\Q((T^{-1/d}))$. The roots have distinct leading terms
of order $T^{1/d}$, by expansion at the simple roots of $aX^d-1$
for $a$ the leading coefficient of $P$. Multiplying $T^{-1/d}$
by a primitive $d$th root of unity gives an inertia generator.
Complex conjugation on coefficients preserves the splitting field
and inverts this generator. On the blocks it therefore acts as
$i\mapsto c-i$. Since every conjugate of $S$ is a translate, we
have $-D=D+b$ for some $b\in\Z/r\Z$. Adding $b/2$ to each block
label makes $D=-D$ in the new labels.

Index the columns by the translates $\tau^j S$ and the rows by the
blocks $i$. Over $\mathbb F_2$ the incidence matrix
\[
                    A_{ij}=\mathbf1_D(i-j)
\]
is symmetric and circulant. For each element of $G$ let $R,C$ be its
row and column permutation matrices. Then $RA=AC$, so $R$ commutes
with $AA^{\mathsf t}=A^2$. Take $v\ge1$ with $2^v\equiv1\pmod r$.
Writing $B$ for the cyclic shift matrix, we have
\[
             A^{2^v}=\left(\sum_{u\in D}B^u\right)^{2^v}
                      =\sum_{u\in D}B^{2^v u}=A.
\]
Since $A^{2^v}$ is a power of $A^2$, it follows that $R$ commutes
with $A$. Hence $AR=AC$. The columns of $A$ are distinct, so $R=C$.
In particular, $H$ fixes the block corresponding to the column of $S$.
\end{proof}

For each $H\in\mathcal H_P$ we now have $\deg f_H\ge r(P)$.
Apply Proposition~\ref{prop:q} to these maps and take
$\varepsilon=1/d$ in \eqref{eq:profile} to obtain
\eqref{eq:individual}. To see sharpness, take a least-degree
outer factor $U$ and an integer $L>0$ with $LU\in\Z[X]$. For
$1\le i\le c_P N^{1/r(P)}$ and $c_P$ small enough the integers
$LU(i)$ lie in an interval of $N$ consecutive integers. All but
boundedly many are distinct by eventual strict monotonicity.
Divide the interval by $L$ and use $U(\Q)\subseteq\mathcal R_P$.

\subsection{The individual count}\label{sec:individual}
For fixed $P$, the Hilbert--Siegel problem of Fried \cite{F86}
asks for a description of $\mathcal R_P\cap\Z$ up to a finite set.
See Fried \cite{Fried}, M\"uller \cite{Mul} and K\"onig
\cite[\S1]{Kon}. K\"onig gives a classification over $\Q$,
building on the solution by Behajaina, K\"onig and Neftin
\cite{BKN} of the problem of Davenport, Lewis and Schinzel
\cite{DLS}. Here a map with two poles, even if it contributes
infinitely many integers, is absorbed in the error in
\eqref{eq:profile}. We use the classification only in this
subsection to describe the polynomial images more explicitly.
Neither main theorem requires it.

Lemma~\ref{lem:cycle} gives a short proof of the odd-degree case
of the Davenport--Lewis--Schinzel problem over $\Q$. Suppose
$g\in\Q[Y]$ is nonconstant and $P(X)-g(Y)$ is reducible over $\Q$.
Put $T=g(Y)$ and write $L$ for the
splitting field of $P(X)-T$. The image $H$ of
$\Gal(L\Q(Y)/\Q(Y))$ in $G$ is intransitive. Its fixed field
$L\cap\Q(Y)$ is rational by L\"uroth's theorem and has one place over infinity, since it
is intermediate in the polynomial map $g$. Thus $H\in\mathcal H_P$
and $g$ factors through $f_H$. The index $[G:H]$ divides both degrees.
If either degree is odd, Lemma~\ref{lem:cycle} gives a common
nonlinear outer factor of $P$ and $g$. For the related question
of fields of definition see Fried \cite[Theorem~1]{FriD} and
Bilu \cite[p.~343]{Bilu}.

Let $\mathcal F(P)$ contain one indecomposable outer factor of each
possible degree, where indecomposable means nonlinear and admitting
no decomposition into two nonlinear polynomials over $\Q$.
Put $D_{4,a}(X)=X^4-4aX^2+2a^2$. If
$P=\mu\circ D_{4,a}\circ W$ with $\mu$ affine of degree one,
$a\in\Q$ and $W\in\Q[X]$, add the \emph{companion}
\[
                         X\longmapsto\mu(-D_{4,2a}(X)/4).
\]
Its rational image is well defined. Indeed a second representation
$\nu\circ D_{4,b}\circ Z$ gives $W=cZ+e$ by uniqueness of the
partition. Comparing coefficients gives $e=0$, $b=a/c^2$ and
$\nu(T)=\mu(c^4 T)$, so the two companions differ by scaling the
argument.

Equation \eqref{eq:profile} holds with $\mathcal E_P$ replaced by
$\bigcup_{f\in\mathcal F(P)} f(\Q)$. The inclusion in $\mathcal R_P$
for the companion follows from
\[
 D_{4,a}(X)+\tfrac14D_{4,2a}(Z)
   =(X^2-XZ+Z^2/2-2a)(X^2+XZ+Z^2/2-2a).
\]
For $P=X^4$ the companion contributes $t=-4u^4$, which is not a
square for $u\ne0$ \cite[Remark~3.1]{Kon}.

Conversely, apply \cite[Theorem~6.1]{BKN} to the reducible
difference $P(X)-f_H(Y)$, with $H\in\mathcal H_P$. In case~(1)
the two polynomials have a common nonlinear outer factor. In
case~(2) the indicated outer pair has odd degree and itself has
reducible difference, by the converse in that theorem. The
preceding argument again gives a common nonlinear outer factor.
In either case take an indecomposable outer factor of the common
one. Case~(3) gives precisely the quartic pair above. Thus
$f_H(\Q)$ lies in the asserted union. See also \cite[\S3, p.~9]{Kon}.

The member $U$ of least degree $r=r(P)$ in this list is unique
up to affine change of argument. Indeed,
$D_{4,a}=(X^2-2a)^2-2a^2$ forces $r=2$ whenever the companion occurs.
If $r<d$ and $j$ is the smallest divisor of $d$ greater than $r$, then
\[
 \#(\mathcal R_P\cap I)=\#(U(\Q)\cap I)+O_d(N^{1/j})
\]
by \eqref{eq:profile} with $\varepsilon=1/d$ and
Proposition~\ref{prop:q}. For $r=d$ the error is
$O_{d,\varepsilon}(N^\varepsilon)$.

We can also account for all overlaps among these images.
For each nonempty subfamily $J\subseteq\mathcal F(P)$ take the
normalized fiber product of its
maps over the target, starting over their common unramified locus
and then completing. Among its geometric components defined over
$\Q$, retain those of genus zero with one pole. Their unique poles
are rational. Write $\mathcal P_J$ for their polynomial maps, taking
one representative per $\Q$-isomorphism class of covers of the target. Write $a(f)$
for the number of rational affine substitutions fixing $f$.
Then
\begin{equation}\label{eq:overlap}
 \#(\mathcal R_P\cap I)=
 \sum_{\varnothing\ne J\subseteq\mathcal F(P)}(-1)^{|J|+1}
       \sum_{f\in\mathcal P_J}\frac{\Vol_I(f)}{a(f)}
       +O_{d,\varepsilon}(N^\varepsilon).
\end{equation}

Indeed common values off the branch locus lift to rational points
of the product. The component through such a point is defined over
$\Q$. Its degree and genus are bounded in terms of $d$, by the
product degree and the branch set. Hence \eqref{eq:np} discards
all but the indicated components at the stated cost. Every retained
map has degree $\lcm_{u\in J}\deg u$. Indeed, an inertia generator
at infinity acts on each factor as a full cycle. A tuple has the
indicated period, and all sheets of a retained map form one orbit.

For two polynomial maps $f,g$ of the same degree, the same argument
shows that a retained component of their product projects with
degree one onto each source. It is the graph of a rational affine
isomorphism, since the poles correspond. Distinct classes in
$\mathcal P_J$ therefore have $O_{d,\varepsilon}(N^\varepsilon)$
common values in $I$. Taking $g=f$ shows that, apart from
$O_{d,\varepsilon}(N^\varepsilon)$ values, each nonempty rational
fiber is a single orbit of the affine automorphism group. This
action is free over the unramified locus, since a deck transformation
fixing a point of a connected
\'etale cover is the identity. Consequently
$\#(f(\Q)\cap I)=\Vol_I(f)/a(f)+O_{d,\varepsilon}(N^\varepsilon)$
by \eqref{eq:volcount}. Inclusion-exclusion proves \eqref{eq:overlap}.

\subsection{The local constants}
Recall $\ch_d=2^{2-2/d}\kappa_d$ from \eqref{eq:constant}. We set
\begin{equation}\label{eq:gamma}
       \gamma_2=\tfrac12\ch_2,\qquad
       \gamma_d=\ch_d\quad(d\ge3).
\end{equation}
We compute $\kappa_2^2=8/3$ and $\kappa_3^3=162/25$.
The recursion below also appears in \cite[item~1]{MO}.

Fix a prime $p$ and give $\Z_p$ measure one. Let $T_{p,r}(e)$
be the largest
measure of the set
\[
 \left\{x\in\Z_p:\sum_{j=1}^r v_p(x-a_j)\ge e\right\},
 \qquad a_1,\ldots,a_r\in\Z_p.
\]
Put $T_{p,r}(e)=1$ for $e\le0$ and $T_{p,0}(e)=0$ for $e>0$.
Grouping the roots by their first digit and rescaling in each class
gives, for $e\ge1$,
\begin{equation}\label{eq:tree}
 T_{p,r}(e)=\frac1p\max_{r_1+\cdots+r_p=r}
                  \sum_{i=1}^p T_{p,r_i}(e-r_i),
 \qquad r_i\ge0.
\end{equation}
The choices of the remaining digits are independent. Write $T_{p,d}^*(e)$
for the same maximum with at least two positive parts at the first
step. Then
\begin{equation}\label{eq:localprod}
 \kappa_d=\prod_p K_p,\qquad
 K_p=\max\big\{1,\max_{e\ge1}p^{e/d}T_{p,d}^*(e)\big\}
     =\max_{e\ge0}p^{e/d}T_{p,d}(e).
\end{equation}

Indeed, for a polynomial of Gauss norm one, replace each integral
root in $\overline{\Q}_p$ by a nearest point of $\Z_p$, which exists
by compactness. Its distance to every $x\in\Z_p$ can only decrease,
by the ultrametric inequality. Nonintegral roots contribute
nothing after Gauss normalization. Add roots in $\Z_p$ to reach
degree $d$. The solution set can only increase, so it still meets
two residue classes at every $p\mid M$. This gives the upper bound
in the first equality of \eqref{eq:localprod}, since $A\ge1$.
Conversely, each occupied root class contains a solution. Combine
the maximizing lists of roots modulo $p^e$ by the Chinese remainder
theorem to obtain one monic polynomial.
Only finitely many pairs $(p,e)$ can improve on one, since
$T_{p,d}^*(e)\le d p^{-e/(d-1)}$ by the root bound above.
For the last equality in \eqref{eq:localprod}, a single positive
part contributes at most one if $e\le d$, and otherwise repeats the
value at $e-d$.

For $d=2$ the two distinct classes give $T_{p,2}^*(e)=2p^{-e}$ for
$e\ge1$, so only $2$ and $3$ improve on one. Allowing a single
class in \eqref{eq:tree} gives $T_{p,2}(2h)=p^{-h}$ and
$T_{p,2}(2h+1)=2p^{-h-1}$ for $h\ge0$. Hence
\[
 T_{p,3}^*(1)=\frac{\min(p,3)}p,\qquad
 T_{p,3}^*(2h)=\frac{p^h+1}{p^{2h}},\qquad
 T_{p,3}^*(2h+1)=\frac{2p^h+1}{p^{2h+1}}\quad(h\ge1).
\]
Indeed, for $e\ge2$ the partition $(2,1)$ does at least as well
as three singletons. For $e\ge2$ the scores $p^{e/3}T_{p,3}^*(e)$ decrease
along each parity class. Their values at $e=2,3$ are at most one
for $p\ge3$ and less than $2^{1/3}$ for $p=2$. Thus only
$2,3,5$ contribute in degree three, all at $e=1$. We obtain
\[
 \kappa_2^2=\frac42\cdot\frac43=\frac83,\qquad
 \kappa_3^3=2\cdot3\cdot\frac{27}{25}=\frac{162}{25}.
\]

\subsection{Extremal polynomials}
Write $\M_d(N)=\max_{\deg f=d}\#(f(\Q)\cap[N])$ for $f\in\Q[X]$.
We claim that
\begin{equation}\label{eq:extremal}
                    \M_d(N)=\gamma_d N^{1/d}+O_d(1).
\end{equation}
The upper bound in \eqref{eq:upper} counts arguments. For a quadratic
every value in $f(\Q)$ has two rational preimages, except possibly the
value at the vertex. Thus the upper bound in \eqref{eq:extremal}
follows in every degree. For the lower bound we must separate the
values when $d\ge3$ (Figure~\ref{fig:cubic}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.425cm,y=.124cm,>=Stealth,font=\small]
 \fill[sea!5] (-12.4,1) rectangle (12.4,29);
 \foreach \k in {1,29}{
   \draw[sea!55,dashed] (-12.4,\k)--(12.4,\k);
   \node[left] at (-12.4,\k) {$\k$};}
 \foreach \a/\b/\t in {-11/6/4,-9/10/18,-6/11/26}{
   \draw[sea!65,densely dotted] (\a,\t)--(\b,\t);
   \node[left,sea,font=\scriptsize] at (-12.4,\t) {$\t$};
 }
 \draw[ochre,densely dashed] (-12.4,12)--(12.4,12);
 \node[left,ochre] at (-12.4,12) {$12$};
 \draw[-Stealth,ink!70] (-12.4,-2.5)--(12.7,-2.5) node[right] {$x$};
 \foreach \i in {-11,...,11}{
   \draw[ink!55] (\i,-2.9)--(\i,-2.1);}
 \foreach \i in {-10,-5,0,5,10}
    \node[below] at (\i,-3) {$\i$};
 \draw[line width=1pt,ink,domain=-11.76:11.76,samples=141,smooth]
       plot(\x,{15+(\x*\x*\x-91*\x)/30});
 \foreach \x in {-11,-9,-6,-5,-4,-1,0,4,5,6,10,11}
    \fill[sea,draw=white,line width=.45pt] (\x,{15+(\x*\x*\x-91*\x)/30}) circle (2.65pt);
 \foreach \x in {-10,1,9}
    \fill[ochre,draw=white,line width=.45pt] (\x,12) circle (2.9pt);
\end{tikzpicture}
\caption{For $f(x)=15+(x^3-91x)/30$ the strip $1\le f(x)\le29$
contains fifteen integral points on the graph but only seven
distinct ordinates. Each of $4,12,18,26$ occurs three times.
The highlighted arguments $-10,1,9$ give $12$. Adding $jx$ for any
nonzero integer $j$ preserves integrality and separates this triple.}\label{fig:cubic}
\end{figure}

By \eqref{eq:localprod} we may fix a maximizing triple $(A,M,H)$
in \eqref{eq:constant} with $A=1$, depending only on $d$.
For $d=3$ take $M=30$ and $H=X^3-X$. Put $R=N^{1/d}$. Choose
$B=B(d)$ large, then $C=C(d,B)$ sufficiently large. For large $N$
put
\[
 W=N-1-2CR^{d-1},\qquad L=2^{2-2/d}(MW/A)^{1/d}.
\]
The polynomial
\[
                 \frac{M(N+1)}2+\frac{MW}2 T_d(2X/L)
\]
has leading coefficient $A$. On $[-L/2,L/2]$ its values have distance
at least $MCR^{d-1}$ from the ends of $[M,MN]$. Round each lower
coefficient to the nearest integer in the corresponding residue
class of $H$ modulo $M$, giving $H_0$. Consider
\[
             H_j=H_0+jMX,\qquad 0\le j\le\lfloor BR^{d-2}\rfloor.
\]
Since $L\ll_d R$, the total change on the interval is
$O_{d,B}(R^{d-1})$, independently of $C$. Thus $H_j(x)/M\in[N]$
for every $j$ and every integer $x$ there with $M\mid H(x)$.
The number of such $x$ is
\begin{equation}\label{eq:construct}
             L\rho(H,M)/M+O_d(1)=\ch_d R+O_d(1).
\end{equation}

For $d=2$ each value occurs at most twice. For $d\ge4$ each pair
of distinct integers in the interval rules out at most one $j$.
There are $O_d(R^2)$ pairs, independently of $B,C$, so taking $B$
large leaves a $j$ separating them all.

For $d=3$ write $H_0=X^3+bX^2+cX+e$. If $H_j(x)=H_j(y)$ for
distinct integers $x,y$, division by $x-y$ gives
\[
 (3x+b)^2+(3x+b)(3y+b)+(3y+b)^2=3b^2-9(c+30j).
\]
Choose $0\le j<121$ so that the right side is $11$ modulo $121$,
possible since $11\nmid270$. This $j$ lies in the allowed range
for large $N$. The form $u^2+uv+v^2$ has no nontrivial zero modulo
$11$, since $\mathbb F_{11}^\times$ has no element of order three.
Divisibility by $11$ thus forces divisibility by $121$, a
contradiction. This proves \eqref{eq:extremal}.

Completing the square identifies $\M_2(N)$ with the largest number
of squares in an integral progression of length $N$, after clearing
denominators by a common square. Rudin \cite[\S4.6]{Rud} asked
for the square-root bound. For the exact extremal problem see
Gonz\'alez-Jim\'enez and Xarles \cite{GX} and Henriksson
\cite[Theorems~A and~B]{Hen}. For powers in progressions see
Nilsson \cite{Nil}. In higher degrees the construction above uses
the freedom to vary the lower coefficients.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
We compare $R_d(N)$ with $\M_\ell(N)$. If $r(P)>\ell$,
\eqref{eq:individual} gives $O_d(N^{1/(\ell+1)})$ reducible
shifts, fewer than $\M_\ell(N)$ for large $N$.

Suppose $P$ has an outer factor $U$ of degree $\ell$. For
$m<s$ dividing $d$ with $m>1$, either $m$ is a power of the odd
prime $\ell$ or $m=\ell=2$. Thus every $f_H$ of degree
$m<s$ factors through an outer factor of $P$ of degree $r>1$
dividing $m$, by Lemma~\ref{lem:cycle}. Since $\ell\mid r$,
refinement of the partitions gives
\[
                   \bigcup_{\substack{H\in\mathcal H_P\\ \deg f_H<s}} f_H(\Q)\subseteq U(\Q).
\]
The union meets $-[N]$ in at most $\M_\ell(N)$ values, by changing
the sign of $U$. If $s<\infty$, the remaining maps have degree at
least $s$ and contribute $O_d(N^{1/s})$ by Proposition~\ref{prop:q}.
Use \eqref{eq:profile} with $\varepsilon=1/d$ in this case. If
$s=\infty$, there are no remaining maps and we use \eqref{eq:profile}
with arbitrary $\varepsilon>0$. This proves the upper bound
in \eqref{eq:max} by \eqref{eq:extremal}.

For the lower bound, take $U$ attaining $\M_\ell(N)$ and
$x_0\in\Q$ with $U(x_0)\in[N]$. For a suitable positive integer
$L$ the polynomial
\[
                     P(X)=-U(x_0+LX^{d/\ell})
\]
is integral, since its constant coefficient is already integral.
For every $b=U(x)\in[N]$ with $x\in\Q$, the polynomial $P+b$ has
$x_0+LX^{d/\ell}-x$ as a proper factor. Hence
$R_d(N)\ge\M_\ell(N)$. In degrees two and three equality holds,
since every reducible polynomial then has a rational root.

Finally the number of shifts failing for at least one of $k$
polynomials is at most $kR_d(N)\ll_d kN^{1/\ell}$. This is less
than $N$ for $N$ a sufficiently large multiple of
$k^{\ell/(\ell-1)}$. For the converse take $k\ge\ell$ and put
\[
 L=\lfloor(k/\ell)^{1/(\ell-1)}\rfloor,\qquad
 P_j(X)=X^d-L^\ell+j,\qquad 0\le j<k.
\]
For each $b\in[L^\ell]$ write $L^\ell-b=q^\ell+j$ with
$q=\lfloor(L^\ell-b)^{1/\ell}\rfloor$. Then
\[
              0\le j<(q+1)^\ell-q^\ell\le\ell L^{\ell-1}\le k .
\]
Thus $P_j(X)+b=X^d-q^\ell$ is reducible, also for $q=0$.
This gives $S_d(k)>L^\ell$ even for monic polynomials, proving
\eqref{eq:simul}.
\end{proof}

\section*{AI use}
OpenAI's ChatGPT and Codex assisted with the developing arguments, literature searches and Lean formalization.


\begin{thebibliography}{99}
\bibitem{AAC} L. Alp\"oge, Anonymous and Claude,
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude}{\emph{Arithmetic}},
formal proof release, December 2026. See A.~V. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/}{verification reports and
readable edition}, 16 December 2026.
\bibitem{Baker} M.~Baker,
\href{https://www.math.utoronto.ca/~ila/ANTBook.pdf}{\emph{Algebraic Number Theory}},
course notes, Math 8803, Georgia Institute of Technology, Fall 2006.
\bibitem{BKN} A.~Behajaina, J.~K\"onig and D.~Neftin,
\href{https://arxiv.org/abs/2603.27728}{\emph{The Davenport--Lewis--Schinzel problem
on the reducibility of $f(X)-g(Y)$}}, arXiv:2603.27728, 2026.
\bibitem{Bilu} Y.~Bilu,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa90/aa9043.pdf}{\emph{Quadratic factors
of $f(x)-g(y)$}}, Acta Arith. \textbf{90} (1999), 341--355.
\bibitem{Survey} D.~Bonolis, L.~B.~Pierce and K.~Woo, \emph{Counting points in thin
sets: A survey}, \arxiv{2603.23334}, 2026.
\bibitem{BPW} D.~Bonolis, L.~B.~Pierce and K.~Woo, \emph{Genuine and strongly genuine
polynomials: With an application to the persistence of Galois groups under
specialization}, \arxiv{2607.01969}, 2026.
\bibitem{CHM} L.~Caporaso, J.~Harris and B.~Mazur,
\href{https://doi.org/10.1090/S0894-0347-97-00195-1}{\emph{Uniformity of rational
points}}, J. Amer. Math. Soc. \textbf{10} (1997), 1--35.
\bibitem{CHMc} L.~Caporaso, J.~Harris and B.~Mazur,
\href{https://doi.org/10.2140/tunis.2022.4.183}{\emph{Uniformity of rational points:
an up-date and corrections}}, Tunis. J. Math. \textbf{4} (2022), 183--201.
\bibitem{CD} A.~Castillo and R.~Dietmann,
\href{https://arxiv.org/abs/1602.00314}{\emph{On Hilbert's irreducibility theorem}},
Acta Arith. \textbf{180} (2017), 1--14.
\bibitem{CG} J.~Cilleruelo and A.~Granville,
\href{https://arxiv.org/abs/math/0608109}{\emph{Lattice points on circles, squares in
arithmetic progressions and sumsets of squares}}, in \emph{Additive Combinatorics},
CRM Proc. Lecture Notes \textbf{43}, Amer. Math. Soc., Providence, RI, 2007,
241--262.
\bibitem{CDHNV} R.~Cluckers, P.~D\`ebes, Y.~I.~Hendel, K.~H.~Nguyen and F.~Vermeulen,
\href{https://doi.org/10.1017/fms.2025.10096}{\emph{Improvements on dimension growth
results and effective Hilbert's irreducibility theorem}}, Forum Math. Sigma
\textbf{13} (2025), e153.
\bibitem{Coh79} S.~D.~Cohen, \emph{The distribution of the Galois groups of integral
polynomials}, Illinois J. Math. \textbf{23} (1979), 135--152.
\bibitem{Cohen} S.~D.~Cohen, \emph{The distribution of Galois groups and Hilbert's
irreducibility theorem}, Proc. London Math. Soc. (3) \textbf{43} (1981), 227--250.
\bibitem{DLS} H.~Davenport, D.~Lewis and A.~Schinzel,
\href{https://doi.org/10.4064/aa-9-1-107-116}{\emph{Polynomials of certain special
types}}, Acta Arith. \textbf{9} (1964), 107--116.
\bibitem{DW} P.~D\`ebes and Y.~Walkowiak,
\href{https://doi.org/10.4310/PAMQ.2008.v4.n4.a4}{\emph{Bounds for Hilbert's
irreducibility theorem}}, Pure Appl. Math. Q. \textbf{4} (2008), no.~4, 1059--1083.
\bibitem{DGH} V.~Dimitrov, Z.~Gao and P.~Habegger,
\href{https://doi.org/10.4007/annals.2021.194.1.4}{\emph{Uniformity in Mordell--Lang
for curves}}, Ann. of Math. (2) \textbf{194} (2021), 237--298.
\bibitem{Fal} G.~Faltings,
\href{https://doi.org/10.1007/BF01388572}{\emph{Endlichkeitss\"atze f\"ur abelsche
Variet\"aten \"uber Zahlk\"orpern}}, Invent. Math. \textbf{73} (1983), 349--366.
Erratum, \textbf{75} (1984), 381.
\bibitem{FriD} M.~D.~Fried, \href{https://doi.org/10.1215/ijm/1256052044}{\emph{The
field of definition of function fields and a problem in the reducibility of
polynomials in two variables}}, Illinois J. Math. \textbf{17} (1973), 128--146.
\bibitem{Fried} M.~D.~Fried, \emph{On Hilbert's irreducibility theorem}, J. Number
Theory \textbf{6} (1974), 211--231.
\bibitem{F86} M.~D.~Fried, \emph{Applications of the classification of simple groups
to monodromy, part II: Davenport and Hilbert--Siegel problems}, preprint, 1986.
\bibitem{GX} E.~Gonz\'alez-Jim\'enez and X.~Xarles,
\href{https://arxiv.org/abs/1301.5122}{\emph{On a conjecture of Rudin on squares in
arithmetic progressions}}, LMS J. Comput. Math. \textbf{17} (2014), 58--76.
\bibitem{Gyo} K.~Gy\H ory, \href{https://doi.org/10.4064/aa-67-3-283-294}{\emph{On
the irreducibility of neighbouring polynomials}}, Acta Arith. \textbf{67} (1994),
283--294.
\bibitem{Haj} L.~Hajdu,
\href{https://doi.org/10.5486/PMD.2004.3224}{\emph{Irreducible polynomials in
arithmetic progressions and a problem of Szegedy}}, Publ. Math. Debrecen \textbf{65}
(2004), 363--370.
\bibitem{Hen} A.~Henriksson, \href{https://hexagonmath.org/2612.05067v1}{\emph{The
strong and super-strong forms of Rudin's conjecture}}, Hexagon 2612.05067v1, 2026.
\bibitem{Hil} D.~Hilbert, \emph{Ueber die Irreducibilit\"at ganzer rationaler
Functionen mit ganzzahligen Coefficienten}, J. Reine Angew. Math. \textbf{110}
(1892), 104--129.
\bibitem{Kon} J.~K\"onig, \href{https://arxiv.org/abs/2611.02434}{\emph{Reducible
fibers of polynomials over integers: the Hilbert--Siegel problem over $\Q$ and its
applications}}, arXiv:2611.02434v2, 2026.
\bibitem{Mul} P.~M\"uller, \href{https://doi.org/10.5802/aif.1907}{\emph{Finiteness
results for Hilbert's irreducibility theorem}}, Ann. Inst. Fourier (Grenoble)
\textbf{52} (2002), 983--1015.
\bibitem{Nil} W.~Nilsson,
\href{https://certxiv.org/abs/certxiv:2612.00101v2}{\emph{The eventual maximum of
powers in arithmetic progressions}}, certXiv 2612.00101v2, 2026.
\bibitem{OAI} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{\emph{Vojta's
conjecture and strong Bombieri--Lang}}, OpenAI Math Release, preprint, 11 December
2026.
\bibitem{PS} M.~Paredes and R.~Sasyk,
\href{https://arxiv.org/abs/2202.10420}{\emph{Effective Hilbert's irreducibility
theorem for global fields}}, Israel J. Math. \textbf{261} (2024), 851--877.
\bibitem{Rogers} K.~M.~Rogers, \href{https://arxiv.org/abs/math/0311013}{\emph{Sharp
van der Corput estimates and minimal divided differences}}, Proc. Amer. Math. Soc.
\textbf{133} (2005), 3543--3550.
\bibitem{Rud} W.~Rudin, \href{https://iumj.org/article/1263/}{\emph{Trigonometric
series with gaps}}, J. Math. Mech. \textbf{9} (1960), 203--227.
\bibitem{SZ} A.~Schinzel and U.~Zannier, \emph{The least admissible value of the
parameter in Hilbert's irreducibility theorem}, Acta Arith. \textbf{69} (1995),
293--302.
\bibitem{Schl} J.~Schleischitz,
\href{https://doi.org/10.17323/1609-4514-2024-24-3-461-489}{\emph{On Wirsing's
problem in small exact degree}}, Mosc. Math. J. \textbf{24} (2024), 461--489.
\bibitem{Local} J.-P.~Serre, \emph{Local Fields}, Graduate Texts in Mathematics 67,
Springer, 1979.
\bibitem{MW} J.-P.~Serre, \emph{Lectures on the Mordell--Weil Theorem}, third
edition, Aspects of Mathematics E15, Vieweg, Braunschweig, 1997.
\bibitem{Serre} J.-P.~Serre, \emph{Topics in Galois Theory}, second edition, A K
Peters, Wellesley, MA, 2008.
\bibitem{SS} I.~D.~Shkredov and J.~Solymosi,
\href{https://arxiv.org/abs/2005.11559}{\emph{The uniformity conjecture in additive
combinatorics}}, SIAM J. Discrete Math. \textbf{35} (2021), 307--321.
\bibitem{EC} J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, second
edition, Graduate Texts in Mathematics 106, Springer, New York, 2009.
\bibitem{Export} A.~V. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/03-effective-mordell-skolem-ridout/index.html\#UniformMordellCountSharpProvedC}{\emph{Effective
Mordell, Skolem and Ridout}}, verification report and Lean proof
export, project~03, 2026. See \texttt{UniformMordellCountSharpProvedC}.
\bibitem{U} A.~V. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/08-uniform-mordell-count/index.html}{\emph{Uniform
Mordell count, verification}}, 2026. See the
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/08-uniform-mordell-count/logs/UniformMordellCount.lean}{published
statement}, definitions of \emph{SmoothCurve}, \emph{genus} and \emph{UniformPoints}.
\bibitem{V} A.~V. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/06-vojta/index.html}{\emph{Vojta,
verification}}, 2026. See the
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/06-vojta/logs/VojtaConjecture.lean}{published
statement}, definitions of \emph{truncatedCount}, \emph{Inequality} and
\emph{VojtaBothDegrees}.
\bibitem{TWX} Q.~Tang, L.~Wu and S.~Xu,
\href{https://hexagonmath.org/2612.02311v1}{\emph{Uniform polynomial bounds for
Hilbert irreducibility under GRH}}, Hexagon 2612.02311v1, 2026.
\bibitem{MO} user600300, \href{https://mathoverflow.net/q/515610}{\emph{Maximum
number of roots of a monic degree-$d$ polynomial modulo $p^k$}}, MathOverflow,
question 515610, 29 September 2026.
\bibitem{Voj} P.~Vojta, \href{https://doi.org/10.1155/S1073792898000658}{\emph{A more
general $abc$ conjecture}}, Int. Math. Res. Not. \textbf{1998}, no.~21, 1103--1116.
\bibitem{Yas} M.~Yasumoto, \href{https://doi.org/10.2307/2274519}{\emph{Algebraic
extensions in nonstandard models and Hilbert's irreducibility theorem}}, J. Symbolic
Logic \textbf{53} (1988), 470--480.
\bibitem{Zyw} D.~Zywina, \emph{Hilbert's irreducibility theorem and the larger
sieve}, \arxiv{1011.6465}, 2010.
\end{thebibliography}
\end{document}